\documentclass[10pt]{article}
\usepackage[a4paper,margin=22mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\title{Exact minimax noise thresholds for a Chebyshev contrast from raw moments}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ ORCID: 0009-0004-1291-515X}
\date{24 December 2026 (Revision 11; disclosure updated 26 December 2026)}
\begin{document}
\maketitle
\begin{abstract}
We estimate the degree-\(n\) Chebyshev moment of an arbitrary probability measure given its first \(n\) raw moments with bounded deterministic noise. On an interval centered at zero or lying to one side of zero, the minimax absolute error is exactly the smaller of one and the noise budget times the weighted dual norm of the nonconstant Chebyshev coefficients, for every degree, noise level, and \(\ell^p\) noise model. Thus positivity cannot improve on linear conversion before saturation. The lower bound uses two positive measures on alternating Lobatto extrema, aligned exactly with a norming direction of the noise ball. For unweighted moments the noise thresholds are of order \(n^{1/(2p)}(1+\sqrt2)^{-n}\) on \([-1,1]\), and \(n^{1/(2p)}(3+2\sqrt2)^{-n}\) on \([0,1]\), with constants uniform in \(p\). An asymmetric interval straddling zero provides an explicit case where positivity does improve on coefficient amplification. For centered unweighted coordinate noise, the first additional raw moment leaves the saturation threshold unchanged, whereas two extra moments increase it by a square-root factor with a sharp constant. The two extra powers also change accuracy before saturation. On the smaller noise scale the limit is \(\min\{\lim\sigma A_n,3-2\sqrt2\}\) when \(\sigma A_n=o(\sqrt n)\); at each fixed interior fraction of the saturation scale the risk is strictly below one, but uniformly above linear interpolation at that fraction. The results concern the specified contrast, not full distribution recovery.
For any fixed number of additional raw moments, every additional same-parity moment increases the deterministic saturation noise by a factor of order \(\sqrt n\). The lower bound is matched by actual nonnegative Lobatto-grid probabilities.
Even observing all raw powers at equal deterministic precision leaves an exponential saturation barrier, with sharp rate \(\log 2\). The all-power exponential rate is attained by consecutive prefixes precisely when their length divided by \(n\) diverges. A finite list of \(O(n^2\log(2n))\) powers already attains that exponential rate.
If orders may be selected sparsely and deterministically, \(\lceil n/2\rceil\) queries instead suffice to match any finite prefix saturation radius exactly, and fewer cannot avoid saturation even without noise. The maximum degree, not the sparse count, must grow superlinearly to attain the all-power exponent. At minimum query count, retaining a strictly improved saturation radius necessarily loses noiseless identifiability. For the third Chebyshev moment, querying only orders 1 and 5 preserves the saturation radius of the prefix through 5, but the exact noiseless minimax error is \(1/5\). In contrast, a single privately randomized order already has worst-case expected absolute error strictly below one exactly when the full available set avoids saturation, even with seed-dependent bounded errors. Even with all orders available, noiseless zero risk still requires \(\lceil n/2\rceil\) queries even for randomized adaptive policies; more generally any polynomial contrast requires its exact number of nonconstant nonzero powers, with a strictly positive lower risk for fewer queries uniform over unbounded order choices. Deterministic adaptive selection can nevertheless avoid complete saturation in even degree $n=2m$ using only $\lfloor m/2\rfloor+1$ raw queries, with a positive bounded-noise window, compared with $m$ fixed orders. For degrees $2,4,6,8,10$ the adaptive counts are exactly $1,2,2,3,3$; the general exact count remains open.
\end{abstract}

\section{Experiment and main result}
Let \(I=[a,b]\), \(a<b\), and let \(\mu\) be a probability measure on \(I\). We observe \(y_k=\int x^k\,d\mu+\eta_k\) for \(1\le k\le n\); the mass is known to be one. For weights \(w_k>0\), assume
\[
 \|(\eta_k/w_k)_{k=1}^n\|_p\le\sigma,\qquad 1\le p\le\infty.
\]
Define \(f_n(x)=T_n((2x-a-b)/(b-a))=\sum_{k=0}^n c_k x^k\), \(q\) dual to \(p\), and \(A=\|(w_k c_k)_{k=1}^n\|_q\). The target is \(\int f_n\,d\mu\), taking values in \([-1,1]\). Write \({\cal R}(\sigma)\) for the infimum over all estimators of their worst-case absolute error. Randomization of the estimator with the readings fixed does not affect the common-observation bounds below. Randomized selection of which orders to read is studied separately in the final section.

Conversion to a well-conditioned polynomial basis and recovery from measurements in that basis are different questions. Gautschi~\cite{gautschi} gives coefficient conditioning for Chebyshev coordinates, and Musco, Musco, Rosenblatt and Singh~\cite{musco} prove distribution-recovery bounds when Chebyshev moments themselves are measured with noise. Wu and Yang~\cite{wuyang} construct statistical lower bounds via moment matching in a different sampling experiment. Here the noise acts on the raw powers, and the question is whether a coefficient amplification can be realized by two \emph{positive} probability distributions with precisely the required observation difference. The known-mass contrast studied here is also distinct from endpoint-profile discrimination with an independent positive background and a noisy zeroth moment, as in the author's \href{https://doi.org/10.5281/zenodo.25307194}{first-loss study} and \href{https://hexagonmath.org/2612.07458v1}{critical-window study}. A threshold for that experiment does not decide whether the coefficient-norm bound here is attained by probability measures.

\begin{theorem}\label{th:exact}
For \(n\ge1\), suppose \(I\) is symmetric about zero, or \(a\ge0\), or \(b\le0\). Then, for all the stated weights and norms,
\[
              {\cal R}(\sigma)=\min\{1,\sigma A\}.
\]
A worst-case common observation is exhibited by two positive measures with support contained in the Lobatto extrema together with one common point of \(I\). At saturation both measures use only the Lobatto extrema, and their target values are \(+1\) and \(-1\).
\end{theorem}

\paragraph{Upper bound.}
Use \(c_0+\sum_{k=1}^n c_k y_k\); H\"older's inequality bounds its error by \(\sigma A\). The constant estimator zero has error at most one.

\paragraph{A positive alias on the Lobatto grid.}
Take increasing nodes \(x_i=(a+b)/2+(b-a)\cos((n-i)\pi/n)/2\), \(0\le i\le n\). Let \(P(x)=\prod_i(x-x_i)\), and \(\ell_i(x)=P(x)/[(x-x_i)P'(x_i)]\). Choose a real norming vector \(d\) with \(\|(d_k/w_k)\|_p=1\) and \(\sum c_k d_k=A\), following the sign of each \(c_k\) and setting \(d_k=0\) whenever \(c_k=0\); this is possible also at the two endpoint norms. Define \(L(g)=\sum_{k=1}^n d_k[x^k]g\). The finite signed measure
\[
               \nu=\sum_i L(\ell_i)\delta_{x_i}
\]
has mass zero, raw moments \(d_k\), and contrast \(A\), by polynomial interpolation. The substantive step is
\begin{equation}\label{eq:sign}
                    f_n(x_i)L(\ell_i)\ge0 .
\end{equation}
Indeed \(f_n(x_i)=(-1)^{n-i}=\operatorname{sgn}P'(x_i)\). If the interval is nonnegative, every quotient \(P(x)/(x-x_i)\) has nonnegative roots, so its monomial coefficients have signs \((-1)^{n-k}\), permitting zeros. These are the signs of the monic version of \(f_n\) on any such interval, since its roots are nonnegative. The definition of \(d\) ensures \(L(P/(x-x_i))\ge0\). If the interval is nonpositive, the same argument uses the common nonnegative signs of coefficients of these monic polynomials.

In the centered case \(P(-x)=(-1)^{n+1}P(x)\). The parity-\(n\) part of \(P(x)/(x-x_i)\) equals
\[
                  \frac{xP(x)}{x^2-x_i^2},
\]
where for \(x_i=0\) this is interpreted as \(P(x)/x\). It is monic with real symmetric roots, counting multiplicities, and hence its coefficients in parity \(n\) have the same alternating signs as \(f_n\) in that parity. Off-parity terms cannot contribute to \(L\). This proves \eqref{eq:sign} also in the centered case.

Consequently \(\|\nu\|_{\rm TV}=\sum_i f_n(x_i)L(\ell_i)=A\), and its Jordan parts \(\nu^\pm\) each have mass \(A/2\). For \(t=\min(\sigma,1/A)\) and any fixed \(u\in I\), put
\[
             \mu_\pm=2t\nu^\pm+(1-tA)\delta_u.
\]
Both are probabilities. Their moment midpoint is an admissible observation under both laws, since the half difference is \(td\), and their contrast half difference is \(tA\). At saturation \eqref{eq:sign} places the two laws exclusively on the respective extreme level sets. A common observation forces worst-case error at least \(tA\) by the scalar triangle inequality (including expected risk for a randomized estimator). This proves the theorem.

\section{What can fail on an asymmetric interval}
The assumption about the position of the interval relative to the raw-moment origin matters. The following criterion is useful even when it fails.

\begin{proposition}
For any interval, saturation at the coefficient threshold \(\sigma=1/A\) occurs if and only if there is a weighted norming direction \(d\) with \(L(\ell_i)f_n(x_i)\ge0\) at every Lobatto node. In that event the whole formula in Theorem~\ref{th:exact} holds. Otherwise the noise required for saturated risk is strictly larger.
\end{proposition}

To see necessity, for each observation the feasible probabilities form a compact set and the range of the contrast is a closed interval. Its midpoint minimizes worst-case error there. The global risk is therefore half the maximal contrast difference of two probabilities at observation distance \(\le2\sigma\), and the maximum is attained by compactness of the feasible moment/contrast set. To saturate, the two measures must have contrasts \(+1\) and \(-1\) and thus be supported on alternating Lobatto extrema. Their half-difference, multiplied by \(A\) at threshold, must have a weighted norming moment direction. The corresponding weights are uniquely its Lagrange-cardinal values by interpolation, proving necessity. Sufficiency and the full formula are the witness construction above.

For example take \(I=[-1/2,1]\), \(n=2\), \(p=\infty\), \(w_1=8\), \(w_2=1\). The degree-two contrast has \(c_1=-16/9\), \(c_2=32/9\) and \(A=160/9\), so amplification alone suggests saturation at \(9/160\). A saturated positive law must be supported on the endpoints, and the negative law is the atom at \(1/4\). With weight \(t\in[0,1]\) at the right endpoint, their first and second moment differences are \(-3/4+3t/2\) and \(3/16+3t/4\). The first term divided by eight never exceeds \(3/32\) in magnitude, so the least weighted distance is \(3/16\), attained at \(t=0\). The exact saturation radius is \(3/32\), strictly above \(9/160\). This counterexample uses the same raw monomials on both sides; translating the interval \emph{and changing the data basis} would be a different noise experiment.

\section{Unweighted threshold across all \texorpdfstring{\(\ell^p\)}{lp} norms}
For \(I=[-1,1]\) put \(B=1+\sqrt2\); for \(I=[0,1]\) put \(B=3+2\sqrt2\). In either case the unweighted coefficients satisfy
\[
                   \|(c_k)_{k=1}^n\|_q
                 \asymp B^n\,n^{-1/(2p)}
                 \qquad (1\le p\le\infty),
\]
with constants independent of \(p,n\). Here and below one may adjust absolute comparison constants for finitely many small degrees.

For a complex point \(z\) let \(R(z)\ge1\) be the modulus of the exterior Joukowski root for \((2z-a-b)/(b-a)\), continuously extended on the interval. Equivalently,
\[
             R+R^{-1}=\frac{2}{b-a}(|z-a|+|z-b|).
\]
On the unit circle the maximum of \(R\) is \(B\), reached at \(z=\pm i\) for the centered case and at \(z=-1\) for \([0,1]\). In the former case the sum equals \(2(|\sin(\theta/2)|+|\cos(\theta/2)|)\); in the latter the distance sum is \(1+\sqrt{2-2\cos\theta}\). In each case \(\log(B/R)\) is locally comparable to the squared angular distance to the maxima, and is bounded below away from those arcs. Thus the integral of \(R^j\) is comparable to \(B^j/\sqrt j\) for \(j\ge1\).

The formula for \(T_n\) in Joukowski coordinates bounds \(|f_n(z)|\) by \(R^n\), and below by \((R^n-R^{-n})/2\). At a maximizing point, its coefficient phases all align, by the sign property of the real roots used above. It follows that the nonconstant coefficient \(\ell^1\) norm is at most \(CB^n\). The coefficient integral gives the \(\ell^\infty\) upper bound \(CB^n/\sqrt n\). Parseval on arcs of width \(n^{-1/2}\) around the maximizing points gives a squared \(\ell^2\) lower bound \(c B^{2n}/\sqrt n\); removing the constant costs at most one, since zero lies in both intervals. Discard coefficients of absolute value at most \(\tau B^n/\sqrt n\), using their maximum times the full \(\ell^1\) sum to bound the discarded squared sum. For a sufficiently small fixed \(\tau\), at least \(c'\sqrt n\) remaining coefficients must each have magnitude at least \(\tau B^n/\sqrt n\), by the \(\ell^\infty\) upper bound and the surviving squared sum. This yields the lower estimate for every \(q\), including \(q=\infty\). Interpolating the two upper norms yields the corresponding upper estimate and keeps the constants uniform. The exact critical noise is \(1/A\), not a bound on the numerical condition number of an arbitrary recovery procedure.

\paragraph{Scope.}
The result concerns the highest specified Chebyshev contrast using precisely the raw moments up to that degree. Observation of higher moments, sampling noise with model-dependent covariance, physical spectral line recovery, and absolute time or frequency resolution are different experiments. In particular no Fourier or nonlinear pressure data are used to justify the least-favorable pair.

\section{One and two extra raw moments on the symmetric interval}
\label{sec:extra}
Keep the target \(T_n\), support \([-1,1]\), exact mass, and unweighted coordinatewise deterministic noise. Let \(\sigma_{\rm sat}(n,m)\) be the smallest noise radius admitting two probability measures with contrast values \(1\) and \(-1\) and intersecting observations of powers 1 through \(m\). Put \(A_n=\sum_{k=1}^n|[x^k]T_n|\), as before. Extra \emph{raw} moments, not extra Chebyshev moments, exhibit a parity distinction.
\begin{theorem}\label{th:extra}
For one extra moment, \(\sigma_{\rm sat}(n,n+1)=1/A_n\) for every \(n\ge1\). For two,
\[
     \sigma_{\rm sat}(n,n+2)
       \sim \frac{\sqrt{\pi}}{3\,2^{1/4}}\frac{\sqrt n}{A_n}.
\]
The scale improves polynomially, not in its exponential base. The statement is about saturation: it does not determine the full risk curve when additional measurements are available.
\end{theorem}

\paragraph{Reduction at saturation.}
The two distributions must be on alternate Lobatto extrema. Reflection, with multiplication by \((-1)^n\) on their signed half-difference, leaves the contrast unchanged and can be averaged with the original signed measure. This preserves the required signs at the nodes and removes all opposite-parity moments without enlarging any coordinate. This proves the one-extra assertion from Theorem~\ref{th:exact}.

Set \(P=2^{1-n}(x^2-1)U_{n-1}\), the monic Lobatto nodal polynomial. For the two-extra case, let \(B_n\) be the maximal contrast of a mass-zero signed measure on the extrema, with the sign dictated by \(T_n\), with every moment from 1 to \(n+2\) in \([-1,1]\). As its total variation is its contrast, dividing its Jordan parts by their common mass gives the two probabilities at noise \(1/B_n\); conversely scale any feasible signed half-difference. Thus \(\sigma_{\rm sat}(n,n+2)=1/B_n\). The extremum exists by interpolation, which bounds every weight in terms of the first \(n\) moments and the mass. We may symmetrize and write \(d_k=\operatorname{sgn}(c_k)h_k\) on the parity of \(n\), where \(c_k=[x^k]T_n\), \(|h_k|\le1\) and \(d_0=0\). The other \(d_k\) are zero.

On the grid the extra moment polynomial is \(E(x)=x^{n+2}-xP(x)\). Its coefficients \(e_k\) have the signs of \(c_k\) where nonzero, and \(e_0=0\). For \(n\ge2\) and \(k\ge1\) of parity \(n\), with \(\alpha=2^{1-n}\),
\[
 r_{n,k}=\frac{|e_k|}{\alpha |c_k|}
        =\frac{(k/n)\bigl(1+(k-2)/n^2\bigr)}
                    {1-((k-2)/n)^2}.
\]
Indeed \(nU_{n-1}=T'_n\), and \((1-x^2)T_n''-xT_n'+n^2T_n=0\) relates consecutive same-parity coefficients. Let \(C\) be the distribution of \(k\ge1\) with probabilities \(|c_k|/A_n\), let \(\bar r=\mathbb E_C r_{n,k}\), and let \(G\) be its \(r\)-tilt, with probabilities \(|e_k|/(\alpha A_n\bar r)\). The new moment condition gives \(|\mathbb E_G h|\le1/(\alpha A_n\bar r)\). Hence
\[
  \frac{B_n}{A_n}\le
      \frac{\mathbb E_C|r_{n,k}-\bar r|}{\bar r}
       +\frac{1}{\alpha A_n\bar r}.                         \tag{6}
\]

\paragraph{Feasible node signs and a nearly optimal direction.}
Choose a nonincreasing median step \(H\) on the degrees, with value \(1\) below a median of \(G\), \(-1\) above, and an intermediate value on the median atom such that \(\mathbb E_G H=0\). It is not sufficient to optimize in an arbitrary signed moment box: the following observation verifies positivity of the resulting node witness.

For each node define \(Q_i=xP/(x^2-x_i^2)\), interpreted as \(P/x\) when \(x_i=0\). As in Theorem~\ref{th:exact}, \(Q_i\) is the parity-\(n\) part of the monic cardinal numerator. Set \(\widetilde Q_i(t)=i^{-n}Q_i(it)\), \(\widetilde E(t)=i^{-n}E(it)\); these have nonnegative coefficients. The identity
\[
             \widetilde E(t)=x_i^2\widetilde Q_i(t)
                          +t^2\bigl(\widetilde Q_i(t)-t^n\bigr)
\]
shows that the degree law \(G\) is a mixture of the normalized coefficient law \(G_i\) of \(\widetilde Q_i\) and that law with the top term deleted and the degree shifted by 2. Zero mixture components are discarded. The degrees under \(G_i\) are a deterministic offset plus twice a sum of independent Bernoulli variables, from its factors \(t^2+r_j^2\). Conditioning on at least one failure and then adding one stochastically increases that sum: sample the index of the first failure with its conditional distribution, and independently draw an unconditional Bernoulli vector. Force the chosen index to fail and preceding indices to succeed, leaving later entries unchanged. The resulting vector has the conditioned law and loses at most one success on each sample. Thus \(G\) stochastically dominates \(G_i\). Since \(H\) decreases, it has \(\mathbb E_{G_i}H\ge0\).

For odd degrees take \(h=H\). For even degrees take \(h=(1-\delta)H+\delta\) on \(k\ge1\) with \(\delta=2^{1-n/2}\), and set \(h_0=0\). Only the central-node \(Q_i=P/x\) can have a nonzero constant term. Its normalized constant weight is at most \(2^{-n/2}\) by its \(n/2\) factors, whose root radii are at most one. Thus the shift \(\delta\) compensates the loss from setting the constant coordinate to zero. All the cardinal weights therefore have the correct sign. Moreover the extra moment is zero in odd degree and is \(\delta\alpha A_n\bar r=o(1)\) in even degree, since \((1+\sqrt2)/(2\sqrt2)<1\) and \(\bar r=O(1)\), as shown next. This yields a feasible \(B_n/A_n\ge\mathbb E_C H-O(\delta)\) for all large \(n\). Degree normalization of \(h\) and the original constraints are unchanged.

\paragraph{The leading constant.}
The positive coefficient generating function for \(C\), before removing the constant atom, is proportional to
\[
  i^{-n}T_n(it)=\tfrac12\left(e^{n\operatorname{arsinh}t}
                          +(-1)^n e^{-n\operatorname{arsinh}t}\right).
\]
Its first two logarithmic derivatives at \(t=1\) give mean \(n/\sqrt2\) and variance \(n/(2\sqrt2)\) up to exponentially small errors times polynomials in \(n\). Removing the constant atom changes them by exponentially small errors as well. The representation as a deterministic parity shift plus twice a sum of independent Bernoulli variables gives a normal limit by the bounded triangular-array CLT and exponential tail bounds for fractional deviations. Put \(t_*=1/\sqrt2\), \(s_*=(2\sqrt2)^{-1/2}\), and \(Z_n=(k-\mathbb E_C k)/(s_*\sqrt n)\). In the bulk the exact ratios satisfy \(r_{n,k}=r(k/n)+O(1/n)\), with \(r(t)=t/(1-t^2)\); globally they are \(O(n)\). Taylor expansion and the tail bound give
\[
 r_{n,k}-\bar r
   =\frac{r'(t_*)s_*}{\sqrt n} Z_n+O_{L^1(C)}(n^{-1}),
 \qquad
 \bar r\longrightarrow r(t_*) .
\]
In particular \(C\) and \(G\) have vanishing TV distance. Any \(G\) median centered and scaled as \(Z_n\) tends to zero, by strict monotonicity of the normal cdf near its median. Therefore \(\mathbb E_C[H Z_n]\to-\sqrt{2/\pi}\) by uniform integrability. Since \(\mathbb E_G H=0\), the covariance identity gives
\[
       \mathbb E_C H
       =-\frac{\mathbb E_C[H(r_{n,k}-\bar r)]}{\bar r}
       \sim \frac{r'(t_*)s_*}{r(t_*)}\sqrt{\frac{2}{\pi n}} .
\]
The upper bound (6) has the same leading term by the CLT and bounded second moments; its second term is exponentially small. Finally \(r'(t_*)s_*/r(t_*)\cdot\sqrt{2/\pi}=3\,2^{1/4}/\sqrt\pi\). This proves the claimed constant for the physical probabilities, not only for the signed-moment relaxation. The accompanying rational computation implements the feasible directions and upper envelope, but the limit uses the proof above.

\paragraph{Finite-degree check.}
The values below bracket \(\sqrt n B_n/A_n\), with the lower values from the feasible median direction and the upper values from (6). The code computes these bounds by rational arithmetic before rounding the display. The limiting value is approximately \(2.012815\).
\[
\begin{array}{c|rr}
 n & \text{Feasible direction} & \text{Upper envelope}\\ \hline
 64 & 1.973517 & 1.979287\\
 65 & 1.957351 & 1.962021\\
 256 & 1.999123 & 2.000734\\
 1025 & 2.009478 & 2.011613\\
 4096 & 2.011708 & 2.012359
\end{array}
\]
The table rounds the lower entries down and the upper entries up (except that entries may be displayed more conservatively). It concerns the coefficient-based proof directions, not unconstrained numerical measures.

\section{The two extra moments below saturation}
Continue with the centered unweighted coordinate-error model on
\([-1,1]\), target \(T_n\), and measured powers through \(n+2\).
Write \(E_n(\sigma)\) for its minimax error,
\(s_n=\sigma_{\mathrm{sat}}(n,n+2)\) for the exact saturation
threshold, \(b=1+\sqrt2\), and \(r=b^{-2}=3-2\sqrt2\).
The preceding section gives \(1/s_n\sim \kappa A_n/\sqrt n\),
\(\kappa=3\,2^{1/4}/\sqrt\pi\).

\begin{theorem}
If \(\sigma_n A_n\to v\in[0,\infty]\) and
\(\sigma_n A_n/\sqrt n\to0\), then
\[
                    E_n(\sigma_n)\longrightarrow \min(v,r).
\]
For every finite \(n\), \(E_n(\sigma)=\sigma A_n\) when
\(0\le\sigma\le1/A_{n+2}\).
At the saturation scale, for each fixed \(0<u<1\),
\[
r+(1-r)u\le \liminf_n E_n(us_n)\le\limsup_n E_n(us_n)
\le\min\left\{r+\tfrac{2\sqrt2}{3}u,\,
                 \tfrac{8u+\sqrt{9-8u^2}}9\right\}<1 .
\]
In particular the risk is not the linear interpolation \(u\) of
the saturation witness. Its exact limiting curve at general
interior \(u\) is not asserted.
\end{theorem}

\paragraph{Exact risk and two legal lower witnesses.}
One half of an observation's feasible contrast diameter is the
optimal radius; take the midpoint for the upper bound and use
a common observation for the lower bound. Equivalently maximize
\(\int T_n\,d\nu\) over signed measures of mass zero, TV at most
one, with each moment \(1,\ldots,n+2\) of magnitude at most
\(\sigma\). Every such \(\nu\) is the half difference of two
probabilities, by adding the same mass \(1-\|\nu\|_{\rm TV}\)
to \(2\nu^+\) and \(2\nu^-\). The dual is
\[
 E_n(\sigma)=\inf_{\deg p\le n+2}
 \bigg\{\|T_n-p\|_\infty+\sigma\sum_{k=1}^{n+2}|[x^k]p|\bigg\}.
 \tag{7}
\]
For \(\sigma>0\) this follows from finite-dimensional convex
duality applied to the compact joint moment/contrast image;
the zero moment vector is strictly inside the noise box.
The support function of the mass-zero TV ball on a residual
is half its range, which is minimized by the free constant.
For zero noise there is exact reconstruction.
Projection onto the parity of \(n\) does not increase either
term. The dual polynomials do not change the observed basis.

Take the negative of the degree-\((n+2)\) norming measure in
Theorem~\ref{th:exact}, normalized to TV one. Call it \(\nu_0\).
Its raw moments are bounded by \(1/A_{n+2}\) through that degree.
At common positive degrees the Chebyshev signs of \(T_n\) and
\(T_{n+2}\) are opposite, so \(\int T_n\,d\nu_0=a_n=A_n/A_{n+2}\).
Using \(\min(1,\sigma A_{n+2})\nu_0\) gives a lower bound
\(\min(\sigma A_n,a_n)\); the direct raw estimator proves the
exact finite assertion for \(\sigma\le1/A_{n+2}\).
Also \(a_n\to r\) from \(i^{-n}T_n(i)\), after excluding its
constant. At \(us_n\) mix \(\nu_0\) with an actual
saturation measure \(\nu_*\) of contrast one, TV one and moment
bound \(s_n\): give \(\nu_*\) weight
\((u-e_n)/(1-e_n)\), \(e_n=1/(s_n A_{n+2})\to0\).
The convex combination is legal and proves the lower envelope.
This uses two positive pairs, not arbitrary independently
chosen moment coordinates.

\paragraph{Cancellation and the lower-noise plateau.}
Choose \(p=T_n+a_nT_{n+2}\) in (7), with residual norm \(a_n\).
For common positive degrees the magnitude ratio is
\[
 H_{n,k}=\frac{n+2}{n}\frac{n+k}{n+2-k};
\]
the extra top coefficient divided by \(A_{n+2}\) is exponentially
small. For \(K\) distributed according to
\(\Pr(K=k)=|[x^k]T_n|/A_n\) on positive degrees,
the coefficient cost divided by \(A_n\) is
\(\mathbb E|1-a_n H_{n,K}|\) plus that extra term.
The coefficient distribution calculation in the preceding
section gives \(K/n\) centered at \(t_*=1/\sqrt2\), fluctuations
\(s_* Z_n/\sqrt n\) with \(s_*^2=(2\sqrt2)^{-1}\), convergence
of \(Z_n\) to a standard Gaussian including its absolute
first moment, and exponential fractional tails. For
\(H(t)=(1+t)/(1-t)\), its logarithmic derivative at \(t_*\) is
\(4\). Taylor expansion in a fixed bulk neighborhood, an \(L^1\)
quadratic remainder \(O(n^{-1})\), and the \(O(n)\) global
size of \(H_{n,k}\) show that the coefficient cost is
\((4s_*\sqrt{2/\pi}+o(1))A_n/\sqrt n\). The lower-noise theorem
now follows from the witness above, this estimator and the
direct raw estimator. At \(\sigma=us_n\) the same computation
gives the upper envelope \(r+(2\sqrt2/3)u\).

\paragraph{A strict upper envelope all the way to saturation.}
Use the preceding notation \(P_n=\alpha(x^2-1)U_{n-1}\),
\(\alpha=2^{1-n}\), and \(\bar r_n=\mathbb E r_{n,K}\to\sqrt2\)
for the same-parity extra-degree coefficient ratio.
Set \(q_n=T_n+xP_n/(\alpha\bar r_n)\). Its monomial cost \(L_n\)
is \(A_n\mathbb E|1-r_{n,K}/\bar r_n|+1/(\alpha\bar r_n)\).
The centered coefficient CLT in the saturation proof gives
\(s_nL_n\to1\). At \(x=\cos\vartheta\),
\[
 q_n(x)=\cos(n\vartheta)
  -\frac{\cos\vartheta\sin\vartheta}{\bar r_n}\sin(n\vartheta).
\]
For \(p=\epsilon q_n\) the residual is bounded by
\(\sqrt{(1-\epsilon)^2+\epsilon^2/(4\bar r_n^2)}\).
Minimizing its limiting upper bound plus \(u\epsilon\) over
\(\epsilon\ge0\) gives \((8u+\sqrt{9-8u^2})/9\).
It is strictly below one for \(u<1\) (the derivative at
\(\epsilon=0\) is \(u-1\)).
Further, \(q_n=T_n\) on the degree-\(n\) Lobatto grid. A legal
signed pair confined to that grid has contrast at most
\(u s_nL_n=u+o(1)\); in an actual optimizing pair at least
\(2\sqrt2\,r(1-u)-o(1)\) of signed variation must lie off the
grid, by the lower envelope and
\(\|T_n-q_n\|_\infty\le1/(2\bar r_n)\).
This is a statement about off-grid support, not distance
separated from the grid. No result for stochastic noise or
a different measurement basis is implied.

\section{The saturation hierarchy for any fixed number of additional moments}
\label{sec:fixed-extra-hierarchy}
The first additional same-parity moment changes the saturation scale by
\(\sqrt n\). Does this stop at the next moment because the measurements
are almost collinear, or because nonnegative measures cannot realize
the needed cancellation? The full fixed-count answer is
\[
 \boxed{\quad \sigma_{\mathrm{sat}}(n,n+d)
   \asymp_d \frac{n^{\lfloor d/2\rfloor/2}}{A_n}
   \quad\text{for every fixed integer }d\ge0.\quad}
\]
Here \(A_n=\sum_{k=1}^{n}|[x^k]T_n|\); the statement concerns the
probability model on \([-1,1]\), known mass, separate deterministic
coordinate errors, and target \(T_n\). The constants are not uniform
in \(d\). This is a saturation result, not the full error curve with
more than two extra moments.

Let \(r=\lfloor d/2\rfloor\), let \(x_i\) be the increasing degree-\(n\)
Lobatto nodes, and let \(P(x)=\prod_{i=0}^n(x-x_i)\).
For polynomials of parity \(n\) use the real sign transform that sends
a coefficient at degree \(k\) to \((-1)^{(n-k)/2}\) times itself,
including degrees above \(n\). With the sign chosen to make the top
coefficient positive, the transform of \(xP\) is
\(F(t)=t^{b}\prod_{j=1}^m(t^2+a_j)\), where \(b\in\{1,2\}\),
\(0<a_j\le1\), and \(2m+b=n+2\).
The degree-\(n\) parity part \(Q_i(x)\) of \(P(x)/(x-x_i)\)
is \(xP(x)/(x^2-x_i^2)\), with polynomial interpretation at zero.
Its transform is \(F(t)/(t^2+x_i^2)\).
For a signed grid measure with zero mass, alternating signs matching
\(T_n\), and measured moments in the unit box, denote its contrast by
\(B\). The saturation radius is the reciprocal of the maximum \(B\):
contrast \(\pm1\) forces each probability to live on its corresponding
extreme nodes, and conversely its two normalized Jordan parts attain
the extremes. Their raw midpoint is feasible exactly when the
half-difference fits the noise box. Compactness ensures attainment.
We may retain just parity \(n\), by projecting the signed measure
onto that parity, which preserves sign alignment and contrast.

\paragraph{Converse.}
Put \(\alpha=2^{1-n}\) and use the probability \(C_n\) on
nonzero degrees proportional to \(|[x^k]T_n|\).
Put \(\Phi(t^k)=(-1)^{(n-k)/2}\int x^k\,d\nu\) on measured
same-parity degrees (and zero on degree zero). Since \(xP=0\) on the
grid, \(\Phi(t^{2l}F)=0\) for \(0\le l<r\).
The deleted coefficients above degree \(n\) in each of these
polynomials have total size \(O_r(n^{l+1})\), by elementary symmetric
sums of the \(a_j\). Hence, with \(h_k=\Phi(t^k)\),
\[
  |\mathbb E_{C_n}R_{l,n}(k)h_k|
     \le C_r n^{l+1}/(\alpha A_n),\qquad
  R_{l,n}(k)=\frac{[t^k]\,t^{2l}F(t)}
                      {\alpha |[x^k]T_n|}.
\]
Only measured moments enter this bound. To analyze the ratios,
the Chebyshev equation gives
\[
 \frac{|[x^{k-2}]T_n|}{|[x^k]T_n|}
       =\frac{k(k-1)}{n^2-(k-2)^2}.
\]
Also \(T_n'=nU_{n-1}\) and
\(P=\alpha(x^2-1)U_{n-1}\), so for \(k\le n\)
\[
 R_{0,n}(k)=\frac{k}{n}\frac{1+(k-2)/n^2}
                               {1-((k-2)/n)^2}.
\]
Shifting this formula down \(2l\) and multiplying the \(l\)
consecutive Chebyshev ratios gives \(R_{l,n}\), with missing
lower-degree coefficients set to zero. In a fixed small
neighborhood of \(u_*=1/\sqrt2\) in \(u=k/n\), this rational
formula converges in every fixed derivative order to
\[
  f_l(u)=\frac{u}{1-u^2}
             \left(\frac{u^2}{1-u^2}\right)^l.
\]
Globally on the finite support it grows at most polynomially in \(n\)
for fixed \(l\). The first \(r\) derivative rows of \(f_l\), \(0\le l<r\),
at \(u_*\) are invertible: divide by the nonzero multiplier
\(u/(1-u^2)\), then use the locally invertible coordinate
\(u^2/(1-u^2)\), in which the functions are monomials of degrees
zero through \(r-1\). Thus for all large \(n\) bounded coefficients
\(c_{l,n}\) match the first \(r\) Taylor coefficients of \(1\) by
\(\sum_{l<r}c_{l,n}R_{l,n}\) at \(u_*\).
The degree-generating polynomial
\(\bigl(\exp(n\operatorname{arsinh}t)+(-1)^n
\exp(-n\operatorname{arsinh}t)\bigr)/2\)
has positive coefficients. Factoring over imaginary roots shows
that the full normalized coefficient law is a constant plus twice
a sum of independent bounded Bernoulli variables. Its mean is
\(nu_*+O(n(1+\sqrt2)^{-2n})\) by differentiating its generator at
one; deletion of the constant affects this exponentially little.
Bounded-sum concentration gives moments
\(\mathbb E_{C_n}|k/n-u_*|^r=O_r(n^{-r/2})\) and exponential tails
outside any fixed neighborhood. Taylor's formula and the global
polynomial bound therefore show
\[
  \mathbb E_{C_n}\big|1-\sum_{l<r}c_{l,n}R_{l,n}\big|
       \le C_r n^{-r/2}.
\]
The costs in the measured-moment bounds are exponentially small
since \(\alpha A_n\asymp ((1+\sqrt2)/2)^n\).
Consequently \(B=A_n\mathbb E_{C_n}h_k\le C_r A_n n^{-r/2}\).
When \(r=0\) the empty Taylor comparison is simply
\(\mathbb E_{C_n}|1|=1\).

\paragraph{Achievability by positive probabilities.}
Choose \(r+1\) distinct fixed real numbers \(\beta_j\) symmetric
about zero, including zero only if \(r+1\) is odd, and set
\(z_j=\exp(i\beta_j/\sqrt n)\), \(s_j=z_j^2\).
For sufficiently large \(n\), the \(s_j\) are distinct.
Let \(w_j=\prod_{k\ne j}(s_j-s_k)^{-1}\).
The \(w_j\) have modulus \(O_r(n^{r/2})\).
Each normalized factor of \(F(z_j)/F(1)\) has squared modulus
\[
  \left|\frac{s_j+a}{1+a}\right|^2
       =1-\frac{4a}{(1+a)^2}\sin^2(\beta_j/\sqrt n),
\]
so \(|F(z_j)/F(1)|\) is bounded uniformly below by a positive
constant for this fixed set of nodes. Define the real functional
\[
 \Psi(G)=(-1)^r\gamma_r n^{-r/2}
          \sum_{j=0}^r w_j\,\frac{F(1)}{F(z_j)}G(z_j),
\]
with fixed sufficiently small \(\gamma_r>0\).
Conjugate nodes make it real, and its norm on each monomial is at
most one. Divided differences give \(\Psi(t^{2l}F)=0\)
for \(0\le l<r\) and, for \(a\in[0,1]\),
\[
     \Psi(F/(t^2+a))=
       \gamma_r n^{-r/2}\frac{F(1)}{\prod_j(s_j+a)}.
\]
The rational identity follows from the partial fractions of
\(\prod_j(z-s_j)^{-1}\) at \(z=-a\). Each conjugate pair in the
denominator is a positive squared modulus; any real node is \(1\).
The product is at most \(2^{r+1}\), so this is positive and at
least \(c_r n^{-r/2}\) times \(F(1)/(1+a)\).

Set the physical mass coordinate to zero, deleting the constant
term of the auxiliary functional on transformed polynomials.
Among the cardinal numerators only the even-\(n\) central one has a
constant term, and there the coefficient divided by the value at
one is at most \(2^{-n/2}\). Thus every cardinal stays positive
with the same uniform lower order. The mass correction leaves
\(\Psi(t^{2l}F)=0\) intact because \(F\) has a positive power of \(t\).
Pull back the sign transform, set opposite parity to zero and
interpolate the first \(n\) moments by Lagrange weights:
the resulting weight at \(x_i\) is the corrected value on \(Q_i\)
divided by \(P'(x_i)\). Its sign is \(T_n(x_i)\).
All higher same-parity moments through \(n+2r\) are the actual
monomial functional values: the interpolating remainder for each
power modulo \(P\) differs by a linear combination of
\(xP,x^3P,\ldots,x^{2r-1}P\), all annihilated. The higher
opposite-parity readings are zero by reflection.
Thus every measured coordinate meets the same unit tolerance.
Summing the positive cardinal values gives
\(B\ge c_r n^{-r/2}(A_n+|[x^0]T_n|)\), by applying the
sign transform to the interpolation identity
\(T_n(x)=\sum_i Q_i(x)/|P'(x_i)|\) and evaluating at \(t=1\).
The normalized positive and negative parts give the actual
probabilities, proving the claimed order of the saturation radius.

\section{All raw powers and a finite ceiling certificate}
Keep the same probability model on \([-1,1]\), the exact mass
and the target \(T_n\), and allow every raw power as an observation
with its own deterministic absolute error bound \(\sigma\).
Write \(\sigma_\infty(n)\) for saturation of this experiment.
There are constants \(c,C>0\) such that
\[
 c\,n^{-1}2^{-n}\le \sigma_\infty(n)\le Cn\,2^{-n}.
\]
The sharp exponential rate is therefore \(\log 2\), rather
than \(\log(1+\sqrt2)\) for just the first \(n\) powers.
Moreover \(O(n^2\log(2n))\) consecutive raw powers already
attain the same exponential rate. This does not assert a
minimal count, a sharp polynomial factor, or any result
on estimating the whole probability law.

\paragraph{The infinite box still has an attainable saturation pair.}
A pair is ambiguous exactly when its raw moment differences
are each at most \(2\sigma\); the coordinatewise midpoint is one
common observation even for infinitely many readings.
The admissible pair set is weakly compact, since it is a closed
intersection of the continuous raw-coordinate inequalities on
a compact probability space. The midpoint of each observation's
feasible contrast interval is minimax. Thus saturation requires
that some ambiguous pair have contrasts \(+1,-1\), and their
supports lie on the corresponding opposite extrema. Write
\(\nu=(\mu_+-\mu_-)/2\). Its mass is zero, variation is one,
and \(|\int x^k\,d\nu|\le\sigma\) for every positive degree.

\paragraph{A physical witness for every degree at once.}
Let \(x_i=\cos(\pi i/n)\), \(1\le i\le n-1\), and
\(B(z)=\prod_i(z-x_i)/(1-x_i z)\), an inner function on
the unit disk. The residues \(w_i=1/B'(x_i)\) in
\(1/B(z)=C_0+\sum_i w_i/(z-x_i)\) alternate in sign,
agreeing with the signs of \(T_n(x_i)\) up to one global sign.
The equality \(B(1/z)=1/B(z)\) shows
\(B(z)=C_0+\sum_i w_i z/(1-x_i z)\).
Hence \(|\sum_i w_i x_i^k|\le1\) for every \(k\ge0\),
by Cauchy's inequality on the unit disk.
If \(n\) is odd, \(B\) is even and the mass is exactly zero.
If \(n\) is even, subtract the mass \(B'(0)\) from its
central-node residue. This changes no positive moment.
For a node nearest zero, \(|x_i|=O(1/n)\),
the monic numerator \(2^{1-n}U_{n-1}\) has derivative
of magnitude \(2^{1-n}n/(1-x_i^2)\) there.
The denominator product is bounded below by
\((1-|x_i|)^{n-1}\), a positive constant.
The residue thus has magnitude at least \(c\,2^n/n\);
at the even central node this remains true and its sign is
unchanged after subtracting a number of modulus at most one
for all sufficiently large \(n\).
Orient the global sign and normalize the positive and
negative Jordan parts by their common mass. They yield actual
probabilities with opposite saturated contrasts and a simultaneous
moment half-difference at most \(Cn\,2^{-n}\).

\paragraph{Converse with all measurements.}
Let \(y_j=\cos((j-\tfrac12)\pi/n)\), \(1\le j\le n\),
and put
\[
 B_T(z)=\prod_j\frac{z-y_j}{1-y_j z}
        =\frac{2^{1-n}T_n(z)}{\prod_j(1-y_j z)}.
\]
The denominator is positive and at most one on the real
interval, by root pairing. Thus \(f(z)=2^{n-1}B_T(z)\)
has \(T_n(x)f(x)\ge1\) at every Lobatto extremum.
For \(R=1+\gamma/n^2\) with small fixed \(\gamma>0\), the
poles remain outside \(R\) and on \(|z|=R\) each factor obeys
\[
 \left|\frac{z-y}{1-yz}\right|^2
 =1+\frac{(R^2-1)(1-y^2)}{|1-yz|^2}
 \le 1+\frac{C(R-1)}{1-|y|}.
\]
The sum of the inverse gaps of the \(y_j\)'s is \(O(n^2)\)
by their quadratic endpoint spacing. Therefore \(B_T\) is
bounded by a constant on \(|z|=R\). Parseval on this circle
followed by weighted Cauchy--Schwarz bounds its positive
Taylor coefficient absolute sum by
\(C(\sum_{k\ge1}R^{-2k})^{1/2}\le C'n\).
The constant coefficient costs nothing because the mass
of \(\nu\) is known. The signed support implies
\(1\le\int f\,d\nu\le C n\,2^n \sigma\), proving the lower
bound with all powers.

\paragraph{A finite certificate at the same exponential rate.}
Truncate the Taylor series of \(B_T\), retaining its parity, at
\[
 m=\lceil C_1 n^2\log(2n)\rceil.
\]
Call the resulting polynomial \(P_m\).
The unit-circle coefficient square sum is one since \(B_T\)
is inner. Thus \(|P_m(1)|\le\sqrt{m+1}\) and the tail at
\(|x|<1\) is at most \(|x|^{m+1}/\sqrt{1-x^2}\).
Add \((1-P_m(1)) x^q\) with \(q\in\{m+1,m+2\}\)
of parity \(n\), obtaining \(G\) with the correct endpoint
values \(1,(-1)^n\).
At an interior extremum set \(s=\sqrt{1-x^2}\);
then \(s\ge\sin(\pi/n)\) and
\[
   |B_T(x)|=\frac{2}{(1+s)^n+(1-s)^n}\ge e^{-ns}.
\]
The formula follows from \(T_n(1/|x|)\) or by continuity at
the possible central node. Since \(|x|^m\le e^{-ms^2/2}\),
both truncation and endpoint repair together cost at most
\((s^{-1}+1+\sqrt{m+1})e^{-ms^2/2}\).
For sufficiently large \(C_1\) this is at most
\(\tfrac12 e^{-ns}\) uniformly over the interior extrema:
use \(ns\ge c>0\), \(s^{-1}=O(n)\), and
\(ms^2\ge C_1(ns)^2\log(2n)\).
Thus \(2^nG\) has the correct signed value at least one
on all extrema, with nonconstant coefficient norm at most
\(C\,2^n\sqrt{m+1}\) by Parseval for the truncation and the
single repair. It gives a converse of the same exponential
rate using only powers through \(q\).
The all-power witness also works in that finite experiment,
so the two exponential rates agree.

\section{Precisely when a finite prefix reaches the all-power exponent}
Let \(m=m(n)\ge n\) and use the same physical consecutive raw powers.
Then the rate \(-n^{-1}\log\sigma_{\rm sat}(n,m(n))\) converges
to the all-power value \(\log 2\) if and only if \(m(n)/n\to\infty\).
No fixed proportional prefix suffices, however large its
constant of proportionality. Conversely every superlinear
prefix suffices, however slowly its ratio to \(n\) grows.

\paragraph{The exact positive-measure dual.}
Write \(s_i=T_n(x_i)=(-1)^i\) on the Lobatto nodes.
Let \(K\) be the compact convex set of half-differences of the
actual raw moment vectors from the two probability simplices
supported on the opposite extrema. The threshold is
\(\min_{z\in K}\|z\|_\infty\).
By finite convex minimax this is the maximum over raw coefficient
vectors of unit \(\ell^1\) norm of half the separation margin
between the two simplices. A free constant centers this margin
between the two supports. Thus the reciprocal threshold is
exactly the minimum nonconstant coefficient norm of a real
polynomial \(p\) of degree at most \(m\) with
\(s_i p(x_i)\ge1\) for all \(i\). In particular a lower bound
on this norm proves existence of a genuine physical positive
alias by compactness, not just a signed relaxation.

\paragraph{A proportional budget leaves a strict exponent gap.}
Suppose \(m\le Cn\) for a fixed \(C\ge1\) and take any separator.
Its real signs force a real zero \(r_i\) in each consecutive
Lobatto interval, giving \(n\) selected zeros. Their empirical
law approximates the arcsine law in the following exact sense:
the sum of a Lipschitz function evaluated at them differs from
\(n\) times its arcsine average by \(O(\operatorname{Lip}(f))\),
by the angular mesh of width \(\pi/n\).

Let \(M=\max_{|z|=1}|p(z)|\) and
\(D=(2\pi)^{-1}\int(\log M-\log|p(e^{i\theta})|)\,d\theta\).
Reflect all exterior roots into the unit disk as
\(w=1/\overline z\), keeping all interior and boundary roots.
The boundary logarithm is a constant plus the sum
of \(\log|1-we^{-i\theta}|\) over the reflected roots
(counting multiplicity).
Therefore the Fourier coefficients of the nonnegative
boundary deficit imply
\(\big|\sum_w w^k\big|\le2kD\) for every \(k\ge1\).
For boundary roots the factor's Fourier identity follows
by radial approximation in \(L^1\); its single logarithmic
singularity is integrable.
For \(0<\rho<1\), the Poisson kernel at \(1\) obeys
\[
  \sum_w\frac{1-|\rho w|^2}{|1-\rho w|^2}
       \le Cn+4D\frac{\rho}{(1-\rho)^2}.
\]
Each summand is positive. Dropping all but the required real
roots gives a lower bound
\(n(2/\sqrt{1-\rho^2}-1)-O_\rho(1)\) by quadrature.
Choose \(\rho=\sqrt{1-(C+1)^{-2}}\), so this arcsine
average is \(2C+1\). Thus
\[
 D\ge\gamma_C n-O_C(1),\qquad
 \gamma_C=\frac{(C+1)(1-\rho)^2}{4\rho}>0 .
\]
This certificate is of order \(C^{-3}\) for large \(C\).

The zero cost and the boundary deficit add, rather than
merely giving two competing lower bounds. At the Lobatto
node \(x_*\) nearest zero, \(|x_*|\le\pi/(2n)\) and
\(|p(x_*)|\ge1\). Poisson--Jensen and the positivity of the
deficit give
\[
 0\le\log|p(x_*)|\le \log M
  -\frac{1-|x_*|}{1+|x_*|}D
  +\sum_{i=1}^n \log\left|\frac{x_*-r_i}{1-r_i x_*}\right|.
\]
All dropped interior zero terms are nonpositive.
The last sum is at most \(-n\log2+O(\sqrt n)\).
To verify this uniformly, replace \(\log|r_i|\) by
\(\log\max(|r_i|,n^{-1/2})\); each comparison to the
displayed logarithm costs
\(O(|x_*|\sqrt n+|x_*|)\).
Quadrature for the truncated function costs \(O(\sqrt n)\);
its integral differs from the arcsine log integral
\(-\log2\) by \(O(n^{-1/2})\).
Therefore \(\log M\ge n(\log2+\gamma_C)-O_C(\sqrt n)\).
The free constant of \(p\) cannot change this exponent:
one node has sign opposite to its constant, so that
the constant's modulus is at most the nonconstant
coefficient cost. The latter is at least \(M/2\).
The exact positive dual proves a strict exponent gap
for every proportional cap.

\paragraph{Every superlinear budget attains the ceiling.}
Let \(y_j\) be the same Chebyshev roots as in Section 7 and use
the regularized rational separator
\[
 B_\delta(z)=\prod_j\frac{z-y_j}{1-(1-\delta)y_jz}.
\]
It has the required real signs and magnitude at least
\(2^{1-n}\) at every extremum, because the denominator is
paired and at most one there. On \(|z|=R=1+\delta/4\)
put \(z=R\zeta\), \(|\zeta|=1\), and \(t=(1-\delta)R\).
Since \(|1-ty\zeta|^2-t|1-y\zeta|^2=(1-t)(1-ty^2)\ge0\),
each factor is at most
\(t^{-1/2}(1+\delta/(4(1-|y|)))\) in modulus.
The quadratic root-endpoint gaps give
\[
         \max_{|z|=R}|B_\delta(z)|
                       \le \exp(O(n\sqrt\delta)).
\]
Indeed the logarithmic sum is bounded by
\(C\sum_{j\ge1}\log(1+C\delta n^2/j^2)
   =O(n\sqrt\delta)\) by comparison to its finite improper
integral on the positive half-line. The factor \(t^{-n/2}\)
costs only \(O(n\delta)\) in the logarithm.
Take \(m_0=\min(m,n^2)\) and \(\delta=A n/m_0\) for a
sufficiently large fixed \(A\). On every superlinear
path, eventually \(\delta\) is small, and the Taylor
tail after degree \(m_0\) is
\[
       O(\delta^{-1})\exp(O(n\sqrt\delta))R^{-m_0}
                              =o(2^{-n})
\]
uniformly at all true extrema including endpoints, since
\(m_0\log R\ge A n/8\) eventually.
Scale the Taylor polynomial by \(2^n\).
It has the correct signed inequalities, degree at most \(m\),
and nonconstant coefficient cost
\(O(\delta^{-1})\,2^n\exp(O(n\sqrt\delta))=2^{n+o(n)}\).
The all-power positive alias also applies to these powers,
so the two exponential bounds match. The same construction
shows that for fixed sufficiently large \(C\), a prefix
\(m=\lfloor Cn\rfloor\) has exponent no more than
\(\log2+O(C^{-1/2})\); we do not identify its exact rate.

\paragraph{Exact variational rate at a fixed ratio.}
For \(m/n\to C\in[1,\infty)\), the limit itself exists and
has the following continuum formula. Let \(\alpha\) be the
arcsine probability on \([-1,1]\), \(U(z)=\int\log|z-r|\,d\alpha(r)\),
and for a nonnegative measure \(\nu\) on the closed unit disk
write \(H_\nu(z)=\int\log|1-\bar w z|\,d\nu(w)\).
Then the exponent is
\[
 \log 2+
 \inf_{\substack{\nu\ge0,\ \|\nu\|\le C-1\\
                  \nu\ {\rm conjugation\ invariant}}}
 \left[\sup_{|z|=1}\{U(z)+H_\nu(z)\}
                 -\inf_{-1\le x\le1}H_\nu(x)\right].
 \tag{30}
\]
The value of this optimization as an elementary function
of \(C\) is not asserted. The strict bound just proved
certifies a nonzero gap for each finite \(C\).

To prove the lower direction, in each alternating interval
select an odd-multiplicity root, taking one copy of it.
The remaining real roots in the interval have even total
multiplicity. Replace every extra root \(u\) in the unit
disk by the factor \(1-\bar u z\), with \(u=0\) meaning the
constant \(1\). It leaves the boundary modulus unchanged and
increases the modulus on the real interval since
\(|1-\bar u x|^2-|x-u|^2=(1-|u|^2)(1-x^2)\).
Conjugate factors are paired; removing the even count of
extra real roots from each interval preserves the desired node
signs up to one global sign. Extra external roots already
have the form of such factors with \(|u|<1\), after a
constant is absorbed. No real root is at a node.
Thus the modified separator has the same disk norm,
and is a constant times the product of its \(n\) selected
factors and at most \(m-n\) factors \(1-\bar w z\).
The empirical selected-root law tends to \(\alpha\);
the extra-root measure with each weight \(1/n\) has
a weakly convergent subsequence with limit admissible
in (30).
At nodes tending to any fixed \(x\) in the open interval,
the selected-root log potential has upper limit at most
\(U(x)=-\log2\), by upper semicontinuity after truncating the
negative singularity, while the extra-factor log potential
converges to \(H_\nu(x)\).
The signed inequalities therefore force the log magnitude
of the constant divided by \(n\) to have lower limit at
least \(\log2-\inf_{|x|<1}H_\nu(x)\).
In the open disk away from the real segment both potentials
converge and the maximum principle bounds the disk norm
below by each interior value. Let the radius tend to one.
The arcsine potential is continuous there; for \(H_\nu\)
the radial limit equals its boundary value, allowing
\(-\infty\). Indeed \(|1-r u|^2\ge r|1-u|^2\)
for \(0<r<1\), \(|u|\le1\), gives a lower bound in terms
of the endpoint integral, and upper semicontinuity gives
the reverse upper limit. The same limit at \(x=\pm1\)
shows the real infimum is unchanged by restricting to
the open interval. This proves the required lower bound
along a minimizing subsequence.

Conversely start with \(\nu\) supported in a strictly smaller
disk. Approximate it by sums of factors with each root
weight \(1/n\), retaining conjugate symmetry and at most
\(m-n\) factors, thinning the mass by \(o(1)\) if needed
at equality. The corresponding \(H\)'s converge uniformly
on the closed disk. Multiply those factors by \(T_n\);
each factor is positive on the real interval or is part of
a positive conjugate pair there. Normalize by the smallest
modulus of their product at the extrema. The result is a
true separator, and on the unit circle the Joukowski formula
bounds \(n^{-1}\log|T_n(z)|\le\log2+U(z)\).
This attains the upper rate for that \(\nu\).
For general \(\nu\), scale its roots by \(r<1\).
The real infimum of its potential decreases by at most
\(-\|\nu\|\log r/2\), by the inequality just used,
while the limsup of the boundary supremum with \(U\) is
no larger than the original value, by joint upper
semicontinuity on the circle and compactness. Thus the
smaller-disk measures have the same infimum in (30).
Finally disk sup norm and the full coefficient absolute
sum differ by at most a polynomial factor in \(m\)
(by Cauchy's bound for each coefficient), and the free
constant is bounded by the nonconstant cost on any signed
separator. Thus the disk optimization gives exactly the
same log rate as the stated physical threshold.

\paragraph{Sharp order of the gap as the proportional ratio grows.}
In fact the gap in (30) is \(\Theta(C^{-3})\) as
\(C\to\infty\). The preceding forced-root estimate gives
the lower order. For the converse let \(f\) be the angular
density of the Poisson balayage of the arcsine law, with
Haar normalization. It integrates to one and
\[
    f(\theta)\le K\bigl(1+\operatorname{dist}
                      (\theta,\{0,\pi\})^{-1/2}\bigr).
\]
Indeed close to an endpoint \(r=\pm1\) put \(t=1-|r|\).
The singular part of the Poisson integral is bounded by a
constant times \(\int_0^1 t^{1/2}/(t^2+\vartheta^2)\,dt\),
where \(\vartheta\) is the distance to that endpoint angle;
splitting at \(t=\vartheta\) gives this bound. The remaining
arcsine region is smooth.

Denote by \(|D_\theta|\) the circle Fourier multiplier
with symbol \(|k|\). Construct a nonnegative \(h\) supported
on two arcs of width \(O(\epsilon)\) around the endpoint angles,
each of height \(K_0\sqrt\epsilon\). Use the scaling of one fixed
even nonnegative cut-off shape \(\phi\) which equals
\(1-\sqrt{|x|}\) in a fixed neighborhood of zero, smooth away
from zero, and has compact support.
On the line,
\(|D_x|\phi(x)=c|x|^{-1/2}+O(1)\) near zero with \(c>0\),
and is bounded below away from the cusp. To check the sign,
the cosine transform with exponential damping gives
\(|D_x||x|^\alpha=-\alpha\tan(\pi\alpha/2)|x|^{\alpha-1}\)
for \(0<\alpha<1\), as a distribution; at \(\alpha=1/2\)
its coefficient is negative. The cut-off only changes this
identity by a locally bounded term since its difference from
the uncut shape is supported away from zero and grows at
most as \(|x|^{1/2}\) at infinity; the kernel is proportional
to \(|x-y|^{-2}\). This also gives \(O(|x|^{-2})\) tails for
the compactly supported shape’s derivative. Periodizing the
line derivative gives the circle derivative by matching its
integer Fourier coefficients; these tails are absolutely
summable away from the cusp.

Consequently \(2|D_\theta|h\) is bounded below by
\(c'K_0|\vartheta|^{-1/2}-O(K_0/\sqrt\epsilon)\) near each
endpoint on a fixed fraction of its scaled arc, and by
\(-O(K_0/\sqrt\epsilon)\) elsewhere.
Choose \(K_0\) fixed to dominate the singular coefficient of
\(f\), then \(\epsilon=A/C^2\) with \(A\) fixed sufficiently
large. The negative remainders and the off-cusp bound on
\(f\) are then absorbed by \(C\) for all large \(C\).
Thus \(g=C+2|D_\theta|h-f\) is nonnegative and has mass \(C-1\).
It is an admissible conjugation-invariant boundary density for
\(\nu\) in (30). The total boundary potential
\(U+H_\nu\) has mean zero and Fourier coefficients
\(-(\widehat f+\widehat g)(k)/(2|k|)\) for \(k\ne0\).
It is therefore \(\bar h-h\), where
\(\bar h=O(\epsilon^{3/2})=O(C^{-3})\).
These boundary identities hold pointwise by the continuity
of the potentials of densities with at most integrable
square-root singularities (truncate the logarithmic kernel
near its pole and use that explicit bound).
For real \(|x|<1\) it follows that
\(H_\nu(x)=\bar h-P[h](x)-H_\alpha(x)\), where \(P\)
is the Poisson extension and \(H_\alpha\) denotes the
factor log integral treating the real root measure as a
disk measure. For \(|x|\le1/2\), \(P[h](x)=O(\bar h)\)
and \(-H_\alpha(x)\ge0\) by root pairing. For
\(1/2<|x|\le1\), \(-H_\alpha(x)\) is bounded below
by a positive constant whereas \(P[h](x)\le\|h\|_\infty
=O(C^{-1})\), also at the endpoints by radial limits.
Thus the real infimum costs at most \(O(C^{-3})\) in (30),
as does the boundary supremum. This proves the matching
inverse-cubic gap, not its leading constant.

\section{Sparse selected orders separate query count from maximum degree}
The preceding degree criterion concerns a \emph{consecutive}
prefix. When distinct raw orders can instead be selected freely,
the number of observations and the highest observation degree
are different resources.

\begin{theorem}
In the same centered interval with exact mass and equal absolute
coordinate errors, for every finite prefix through \(m\ge n\)
there exists a subset of exactly \(\lceil n/2\rceil\) positive
orders with the \emph{same} saturation radius as that prefix.
With fewer than \(\lceil n/2\rceil\) positive raw orders, however
selected in a fixed deterministic set before reading, the error is completely saturated already at zero
noise. Consequently \(\lceil n/2\rceil\) selected orders suffice
for the all-power exponential rate, but the highest selected
order must be superlinear on any sequence attaining that rate.
The full sub-saturation risk curve is not claimed to be
preserved.
\end{theorem}

\paragraph{Symmetry and the size of the physical saturation problem.}
Let \(\nu=(\mu_+-\mu_-)/2\) on alternating Lobatto extrema as
above and let \(R x=-x\). Replace it by
\((\nu+(-1)^n R_*\nu)/2\). This preserves mass zero, variation
one, total contrast one, and alignment with \(T_n\). At any
measured order \(k\), it preserves the moment if \(k\equiv n\)
modulo two and makes it zero otherwise. Thus for \emph{any}
subset of orders the exact threshold is the minimization
over this one reflection-reduced physical polytope \(P\).

For \(n=2r\), each reflection orbit has one mass variable
(the combined mass for a pair), and there are \(r+1\) orbits.
With fixed sign on each orbit, the total variable for each sign
is exactly \(1/2\). The affine dimension is \(r-1\).
For \(n=2r+1\), each of the \(r+1\) reflection pairs consists of
two opposite signs; the magnitudes coincide on the pair.
The only constraint on their nonnegative magnitudes is
that their sum is \(1/2\), so the dimension is \(r\).
In both cases the dimension is \(d=\lceil n/2\rceil-1\).
Orbit sign conventions can equivalently use masses rescaled
by any fixed positive factor; moments remain linear functionals.

\paragraph{Exact sparsification of the simultaneous box.}
In affine coordinates \(w\in P\), write
\[
 f(w)=\max_{1\le k\le m,\ \tau=\pm1}\tau\int x^k\,d\nu_w.
\]
It is the maximum of finitely many affine functions.
At a minimizer \(w_*\), there is a subgradient \(g\) in the
convex hull of the gradients of active signed orders such that
\(g\cdot(w-w_*)\ge0\) for \(w\in P\).
This is the first-order convex optimum condition on the
polytope, or equivalently the linear-program dual.
By Carath\'eodory within the affine span, \(g\) needs at most
\(d+1\) active signed gradients.
Keep the corresponding unsigned orders. The maximum over
those kept absolute moments is bounded below at every \(w\)
by the same convex combination of active affine functions,
which is \(f(w_*)+g\cdot(w-w_*)\ge f(w_*)\).
It also equals \(f(w_*)\) at \(w_*\), proving exact
preservation of the threshold. The prefix threshold is
positive for \(m\ge n\) by testing \(T_n\); the lower
result below therefore implies the selected set contains
exactly \(d+1\) distinct orders. This provides an explicit
linear-programming selection procedure, dependent only on
\(n,m\) and not on the unknown law or any observed data.

\paragraph{Fewer selected powers leave a physical noiseless alias.}
Discard the measured orders of the opposite parity, since
they already vanish by symmetry. For even \(n=2r\), let
\(q\le r-1\) be the number of remaining orders. Pick \(q+2\)
consecutive reflection orbits ordered by their nonnegative
node \(x\), whose alternating signs agree with \(T_n\)
up to one global sign. Set \(y=x^2\) and take the
\((q+1)\times(q+2)\) evaluation matrix of the \(q\)
distinct positive monomials in \(y\) and the constant.
Its maximal minors are strictly positive in increasing
column order. In particular, if a column has \(y=0\),
expand that minor along this column: the constant entry
is one and the remaining positive-node minors are strictly
positive. Alternating cofactors give a nonzero null vector
with alternating signs, hence a symmetric signed grid
measure of the required signs whose mass and selected
moments all vanish.

For odd \(n=2r+1\), let \(q\le r\) be the number of
measured odd orders. Pick \(q+1\) consecutive positive
nodes in increasing order. The evaluation matrix of those
odd powers has all \(q\times q\) minors strictly positive;
cofactors give an alternating signed kernel vector.
Reflect each signed mass to the negative node with opposite
sign; total mass is automatically zero and all selected
odd moments vanish. The case \(q=0\) is the single-pair
construction with no matrix constraint.
Strict positivity of the stated generalized Vandermonde
minors on positive nodes follows from Descartes' rule:
a nonzero linear combination of \(j\) distinct positive
powers (possibly including zero) cannot have \(j\) positive
zeros. The sign is constant on the ordered positive
chamber and is positive on sufficiently separated
geometric nodes by the determinant's dominant ordered
monomial term. In either parity normalize the Jordan
parts separately to unit mass; their masses are equal
and positive, their contrasts are opposite extremes,
and their noiseless selected readings are identical.

For the exponential-rate consequence, sparsify a superlinear
prefix from the preceding section. Conversely every sparse
set of maximum order \(m\) contains no more information
than the consecutive prefix through \(m\). If \(m/n\)
does not diverge, a bounded-ratio subsequence has the strict
exponent gap already shown (and for \(m<n\) the full prefix
itself admits an exact extreme alias, using the degree-\(n\)
Lobatto barycentric weights). Thus the largest needed
degree, not the count of selected powers, must grow
superlinearly.

\section{Minimum-count saturation versus exact identifiability}
Continue with the centered interval \([-1,1]\), target \(T_n\), and
unweighted coordinate error bound \(\sigma\). For a finite set \(J\)
of positive raw orders, write \(\mathcal R_J(\sigma)\) for the
minimax absolute error. The dual in (7) extends to arbitrary \(J\):
\[
 \mathcal R_J(\sigma)=\inf_{a_0,(a_j)_{j\in J}}
 \left(\left\|T_n-a_0-\sum_{j\in J}a_j x^j\right\|_\infty
                +\sigma\sum_{j\in J}|a_j|\right).
 \tag{Design.1}
\]
Indeed the midpoint of a feasible contrast interval attains its
half-width; its worst radius is the support value over mass-zero
signed measures of TV at most one with the measured moments bounded
by \(\sigma\). Such a measure is the half-difference of two
probability measures by padding their positive and negative parts
with the same mass. The support function of the mass-zero TV ball
is half the oscillation, absorbed by the free constant. Convex
separation in the measured moments then gives (Design.1) for
\(\sigma>0\). At zero noise, Hahn--Banach on the finite-dimensional
polynomial subspace, followed by Riesz representation on
\(C([-1,1])\), gives the uniform distance to that subspace.
Alternatively take \(\sigma\downarrow0\) and use compactness of the
dual feasible signed measures and a best approximation for the
upper bound. Thus the formula retains the actual moment measurement
model and does not assume a linear estimator is optimal.

\begin{proposition}
Let \(q=\lceil n/2\rceil\) and fix a prefix through \(m\ge n\).
If its saturation radius is strictly greater than that of the
prefix through \(n\), no fixed \(q\)-query design can both preserve the
improved radius and identify the contrast exactly at zero noise.
\end{proposition}
Indeed (Design.1) shows that noiseless identification demands
\(T_n\in\operatorname{span}(1,\{x^j:j\in J\})\), since this
finite-dimensional subspace is closed. Its \(q\) nonconstant
monomial coefficients, at all positive orders of the same parity
as \(n\) through \(n\), are nonzero. At budget \(q\) the only
exact design is precisely this parity set. Reflecting and, if
needed, exchanging the two contrast endpoints lets a saturation
pair be symmetrized to agree on every wrong-parity moment. Thus
this canonical set has the same saturation radius as the prefix
through \(n\), not the strictly greater target. The tradeoff
applies even when the noise is arbitrarily small.

\paragraph{A sharp physical example.}
For \(T_3=4x^3-3x\), the two queried orders \(J=\{1,5\}\)
have the same saturation radius \(5/27\) as the full prefix
through 5. To see this, reflection symmetry reduces contrast
endpoints to a probability with weights \(w,1-w\) at \(1,-1/2\),
and its reflection. Odd order \(j\) imposes half-gap
\(\lvert w-(1-w)2^{-j}\rvert\) and even orders impose no gap.
The signed third gap lies between the signed first and fifth.
The two endpoint gaps are balanced oppositely at \(w=17/81\)
and their absolute values there are \(5/27\); the piecewise
linear maximum is minimized at this balance.

Nevertheless, the exact noiseless risk for \(\{1,5\}\) is \(1/5\),
against zero for the prefix. The polynomial
\(-2x+(16/5)x^5\) has residual \(-T_5/5\), proving the upper
bound. For an explicit lower witness let
\[
 a=\cos(\pi/5),\qquad b=\cos(2\pi/5),\qquad
 w_3=1,\qquad w_2=\frac{b-b^5}{a-a^5},\qquad
 w_1=a w_2-b>0.
\]
The strict positivity of \(w_1\) follows from
\(a w_2-b=b(a^4-b^4)/(1-a^4)>0\).
Normalize these weights to sum to one and place them at
\(-1,a,-b\), respectively. The measured first and fifth
moments are both zero: the first equation is the definition
of \(w_1\), and subtracting it from the fifth gives
\((a^5-a)w_2+(b-b^5)=0\).
At all three support points \(T_5=-1\), so the target
expectation is \(1/5\) by the polynomial residual identity.
The reflected probability has the identical noiseless
readings and target value \(-1/5\). Both probabilities are
nonnegative and normalized. Unlike the saturation witness,
these measures need not lie on the extrema of \(T_3\).

The example concerns the same deterministic experiment with
different choices of raw orders, not a comparison to direct
Chebyshev measurements or a statement about recovery of the
entire probability law.

\section{Private randomized queries versus deterministic saturation}
The sparse count theorem concerns a fixed, deterministic set of observed
orders. A randomized estimator after all such readings cannot improve
a common-observation lower bound; randomizing the \emph{choice of order}
is a different information resource. We distinguish the expected
absolute loss with a fixed unknown probability law from a guarantee
required simultaneously for every seed (see also the general
information-complexity distinctions in \cite{novak}).

Fix $n\ge1$, the centered probability model, and a finite nonempty set
$J$ of available positive orders. Let $r_J(\sigma)=\mathcal R_J(\sigma)$
be the risk if they are all read as in (Design.1). In the randomized
experiment a single seed, independent of the unknown law $\mu$,
selects one $j\in J$ and obtains $y_j=\int x^j\,d\mu+\eta$ with
$|\eta|\le\sigma$. The noise can depend on the chosen order and even
the seed. The adversary chooses the law before the seed; the loss is
worst-case over laws and allowable noise responses, then expected
over the seed. Write $R_1^{\rm rand}(J,\sigma)$ for the infimum of
this worst-case expected absolute loss. No randomness or statistical
model of the noise is assumed.

\begin{theorem}\label{randthreshold}
For every finite $J$ and $\sigma\ge0$,
\[
 R_1^{\rm rand}(J,\sigma)=1
               \quad\Longleftrightarrow\quad r_J(\sigma)=1.
\]
If the full set avoids saturation then one privately randomized
raw-moment reading suffices to achieve strictly less than one in
worst-case expected loss. More explicitly, given any polynomial
$p(x)=a_0+\sum_{j\in J}a_jx^j$ with
\[
       r=\|T_n-p\|_\infty+\sigma L<1,
       \quad L=\sum_{j\in J}|a_j|,\quad
       B=|a_0|+(1+\sigma)L,
\]
the one-query risk is at most
\[
       1-\min\{1,1/(4B)\}(1-r).
\]
The same equivalence holds when all positive integer orders are
available, including at the infinite-power saturation boundary,
even though the one-query procedure may use only a finite
distribution over orders.
\end{theorem}
\begin{proof}
If $r_J=1$, compactness of the probability-pair set gives two
laws with target values $\pm1$ and a common admissible reading
for every order in $J$. Let the adversary return that common
reading at each query. For the same seed every transcript and
output under the two laws agree, so the sum of the two expected
losses is at least two. This argument holds even for an arbitrary
number of adaptive randomized queries.

Conversely, (Design.1) gives a polynomial with $r<1$ (the constant
polynomial alone cannot achieve this, so $L>0$).
Choose $j$ with probability $|a_j|/L$ and put
\[
       Z=a_0+L\operatorname{sgn}(a_j)y_j,
       \qquad X=cZ,\quad c=\min\{1,1/(4B)\}.
\]
Then $|Z|\le B$, and with $t=\int T_n\,d\mu$,
$|\mathbb E Z-t|\le r$ by the triangle inequality even if the
error changes with the seed. In particular $|X|\le1/4$.
When $|t|\ge1/2$,
\[
 \mathbb E|X-t|=|t|-c\operatorname{sgn}(t)\mathbb E Z
          \le(1-c)|t|+cr\le1-c(1-r).
\]
For $|t|<1/2$ the absolute loss is at most $3/4$. Evaluating
the polynomial approximation at an extreme point gives $B\ge1-r$,
so $c(1-r)\le1/4$. This proves the claimed uniform bound, including
at zero noise.

For countably many orders, the full risk is the half-width
formula on a weakly compact feasible pair set, as before. If
it equals one the common extreme pair works for every
possible query. Otherwise the nested sets of pairs with targets
$+1,-1$ satisfying the first $m$ coordinate inequalities cannot
all be nonempty: compactness would give a pair satisfying all.
Some finite prefix therefore already avoids saturation, and its
one-query algorithm applies. No infinite query list is required.
\end{proof}

Thus the minimum count for avoiding \emph{complete saturation}
under randomized expected loss is one, rather than
$\lceil n/2\rceil$ for fixed deterministic queries, whenever the
full collection avoids saturation. Zero queries still have initial
error one since the output is independent of $\mu$. The
all-power exponential threshold remains exactly the one proved
earlier; the guarantee is not an assertion of order-one
accuracy margin at large $n$.

For a useful explicit noiseless comparison, take $J$ to contain
the canonical parity orders through $n$ and set $p=T_n$,
$B=|a_0|+L$. At $\sigma=0$ the same $Z$ has expectation $t$.
With $s=B/(B+1)$ use $X=(s/B)Z$. For $|t|\ge s$ the
loss is $(1-s/B)|t|\le s$. For $|t|\le s$, convexity
of $|t-X|$ as a function of $X\in[-s,s]$ gives
$|t-X|\le s-tX/s$, hence expected loss at most
$s-t^2/B\le s$. Therefore
\[
            R_1^{\rm rand}(J,0)\le \frac{B}{B+1}.
\]
For $n=3$ this gives at most $7/8$, where any single
fixed raw order suffers complete saturation at zero noise.
The bound is a constructive, not necessarily optimal,
one-query accuracy. In general $B$ grows exponentially
and the proved improvement over one may be small.

\begin{theorem}\label{randexact}
For a finite available prefix through $m\ge n$, the minimum
hard query budget for noiseless zero minimax expected error
remains exactly $q=\lceil n/2\rceil$, even when the order selection
is randomized and adaptive, and arbitrary real-valued nonlinear
estimators are permitted. If $k<q$, the minimax error is strictly
positive for each fixed $m,n,k$.
\end{theorem}
\begin{proof}
The canonical $q$ parity orders suffice deterministically. For the
lower bound take $\mu_0$ uniform on $[-1,1]$. For each subset
$S\subset\{1,\ldots,m\}$ of at most $k$ positive orders,
let $P_S$ be the $L^2(\mu_0)$ residual of $T_n$ after orthogonal
projection onto $\operatorname{span}(1,\{x^j:j\in S\})$.
It is a nonzero continuous polynomial by uniqueness of the
monomial coefficients and the presence of $q$ nonzero nonconstant
coefficients in $T_n$. It has mean and measured moments zero.
The probability law
\[
             d\mu_S=(1+P_S/\|P_S\|_\infty)\,d\mu_0
\]
has exactly the same readings on $S$ and a positive target
difference $\Delta_S=\|P_S\|_{L^2(\mu_0)}^2/\|P_S\|_\infty$
from $\mu_0$. This construction is valid even if repeated queries
are used, since the measurements are exact.
Freeze each possible seed of any adaptive policy and run it
against $\mu_0$. The set of queried orders is one of the
finitely many $S$ just considered. On the event that it equals
$S$, running against $\mu_S$ with the same seed yields the
identical transcript by induction over the query sequence,
including the stopping time and output. If the event has
probability $\pi_S$, the sum of the expected losses on the two
laws is at least $\pi_S\Delta_S$. Set
$N=\sum_{j=0}^k\binom mj$ and
$\Delta_*=\min_{|S|\le k}\Delta_S>0$. Some $S$ has
$\pi_S\ge1/N$, giving a policy-independent worst-case
expected loss at least $\Delta_* /(2N)>0$.
The proof uses two laws chosen before the actual seed, not
a seed-dependent least-favorable input.
\end{proof}

The distinction is between the onset of any useful information
and exact reconstruction. A deterministic full-prefix noise
threshold, a one-query expected-risk threshold, and the
query budget for noiseless zero risk cannot be interchanged.
The latter theorem concerns finite available prefixes; no
degree-uniform positive lower risk is asserted. The
general adaptive deterministic saturation count and sharp
randomized sub-saturation curve remain separate open problems.

\section{Unbounded adaptive orders cannot reduce exact query count}
The finite-prefix theorem above used a finite union over possible
query sets. Its lower bound can degenerate when the permitted
maximum order grows, and no such union suffices for an unbounded
order menu. We give a single positive-probability prior, independent
of the policy and seed, supported on one fixed finite set of sites.
It provides a strictly positive lower bound uniform over all order
choices. This also identifies what feature of the Chebyshev contrast
sets the exact query count.

\begin{theorem}[Exact information count for any polynomial]
\label{thm:unbounded}
Let $I$ be any nondegenerate compact real interval, let the mass
of the unknown probability law $\mu$ on $I$ be exactly one,
and let the target be
\[
             \int F(x)\,d\mu(x),\qquad
             F(x)=c_0+\sum_{j\in J}c_j x^j
\]
where $J$ is a finite nonempty set of positive integer powers
with nonzero coefficients, $q=|J|$. Each query gives one exact
raw moment at any positive integer order, without any upper
bound on the order. Orders and the terminal estimate can depend
arbitrarily measurably on earlier replies and a private random seed
independent of $\mu$. For a deterministic hard query cap $k<q$,
the infimum of the worst-case expected absolute error over
all such policies is strictly positive, bounded below by a
constant depending only on $I,F,k$ and not on any order cutoff.
Thus the exact minimum query count for zero minimax risk is $q$.
The same conclusion holds on a strictly positive interval
even if any positive real exponent is allowed, rather than
only integer orders. In particular for $T_n$ on $[-1,1]$, the
exact count with all positive integer orders is
$\lceil n/2\rceil$.
\end{theorem}

\begin{proof}
The upper is to read the $q$ powers in the polynomial.
We prove a uniform information obstruction with a positive
prior to handle both unbounded orders and adaptivity.
Select $D=2q$ distinct physical sites
$x_i=x_0\rho^i$, $i=0,\ldots,D-1$, with $x_0\ne0$ and
$0<\rho<1$ such that all sites lie in $I$.
Such a choice is possible in a same-sign subinterval by
taking $x_0$ interior and $\rho$ sufficiently close to
one. On a positive interval use $x_0>0$.
Let $v(t)=(1,t,\ldots,t^{D-1})\in\mathbb R^D$.
All order $s$ observation rows, after division by the
known nonzero factor $x_0^s$, are $v(\rho^s)$.
The exact mass corresponds to $v(1)$, and the target
row of site values is
\[
 f=c_0 v(1)+\sum_{j\in J} a_j v(t_j),
       \qquad a_j=c_j x_0^j\ne0,\quad t_j=\rho^j .
\]
The same rows result for real $s>0$ on the positive
subinterval. Arbitrarily large, nearby, or small positive
orders all have parameters in $[0,1]$ after closure.

\paragraph{A uniform separating polynomial.}
For any at most $k$ selected order parameters
$z_1,\ldots,z_k\in[0,1]$ (padding missing queries with
zeros is harmless for this estimate), let $V$ be the span
of the actual selected rows and $v(1)$. Set
\[
          P(t)=(t-1)\prod_{a=1}^{k}(t-z_a).
\]
For $\ell=0,\ldots,q-1$, the coefficient vector $b_\ell$
of $t^\ell P(t)$, padded to length $D$, belongs to $V^\perp$,
since evaluation at each actual parameter and at one
vanishes. The degree is at most $k+q\le2q-1$ and
$\|b_\ell\|_2\le2^{k+1}$ by the product coefficient
$\ell^1$ bound. The target inner products are
\[
 b_\ell\cdot f=\sum_{j\in J}a_j P(t_j)t_j^\ell .
\]
Write $\Delta=\min_{i\ne j}|t_i-t_j|>0$ for $q>1$,
and take $\Delta=1$ if $q=1$.
Also set $d_0=\min_j(1-t_j)>0$ and
$a_*=\min_j|a_j|>0$. The disjoint neighborhoods of
radius $\Delta/3$ about the $q$ target parameters cannot
all contain one of the $k<q$ query parameters.
For at least one target $j_*$ we have
$|a_{j_*}P(t_{j_*})|\ge a_*d_0(\Delta/3)^k$.
The degree-$(q-1)$ Lagrange interpolation polynomial
which is one at $t_{j_*}$ and zero at the remaining
target parameters has coefficient $\ell^1$ norm
at most $(2/\Delta)^{q-1}$. Pairing its coefficient
vector with the displayed $q$ inner products yields
$a_{j_*}P(t_{j_*})$. Thus, with the Euclidean projection,
\begin{equation}\label{eq:uniformdistance}
 \|\operatorname{proj}_{V^\perp} f\|_2\ge
 \gamma:=2^{-(k+1)}a_*d_0(\Delta/3)^k
                        (\Delta/2)^{q-1}>0 .
\end{equation}
For $q=1,k=0$ use the constant interpolation polynomial
and the same formula. This proof covers repeated parameters
and limits at zero or one; it never needs to assume that
an arbitrary high-order Vandermonde inference is
well conditioned. The lower bound is independent of
the selected order values.

\paragraph{A prior on legitimate probabilities.}
Let $E=v(1)^\perp$ be the $(D-1)$-dimensional real
mass-zero space. Fix a single prior $Z$ uniform on its
Euclidean unit ball and use the physical weights
\[
                 w_i=D^{-1}+\varepsilon Z_i,
                 \qquad \varepsilon=1/(2D).
\]
All these laws $\sum_i w_i\delta_{x_i}$ have mass one
and every weight is at least $1/(2D)$, independently
of the actual policy and seed. The sites and prior
may be public knowledge. The readings are exact
linear observations of $Z$ after known offsets
and scalings are removed. The target is a fixed
constant plus $\varepsilon f\cdot Z$.
We next show that adaptive selection cannot remove
the uniform residual in \eqref{eq:uniformdistance}
by concentrating its transcripts on thin parts of
the ball.

Condition first on the private seed and consider any
measurable deterministic adaptive rule. Inductively,
given its previous observations the conditional law
of $Z$ is uniform in an affine slice of the unit ball:
a ball of radius $R$ in the subspace orthogonal to the
already observed rows and to mass. This is true before
the first query and follows at each independent query by
orthogonal coordinate disintegration of Lebesgue
measure on a ball. Indeed the next row, fixed by the
observed history, either gives no new information
(a dependent row) or gives one coordinate along
its normalized projection into the residual subspace.
The conditional law at that coordinate is uniform on
the corresponding perpendicular ball. These statements
hold almost surely for each actual sequence of
conditional replies (using measurable regular conditional
laws); they do not require differentiation of the
selection rule. Stop or repeated queries can be
padded with dependent steps for the estimate.

If the residual dimension before an independent step
is $d$, that new coordinate relative to the slice center
has squared mean $R^2/(d+2)$ by rotational symmetry
of the uniform $d$-ball (the squared radius has mean
$dR^2/(d+2)$). The squared slice radius is reduced
by precisely that coordinate squared. Since before
any of at most $k$ independent queries $d\ge D-k$,
iteration, also allowing dependent steps, gives
\[
 \mathbb E R_{\rm fin}^2
      \ge (1-1/(D-k+2))^k .
\]
Thus the posterior radius cannot be arbitrarily small on
average by adaptively choosing very high orders.
The same bound holds after averaging the independent
private seed.

On every terminal observed slice, the remaining target
variation is a one-dimensional coordinate of a uniform
residual-dimensional ball, multiplied by
$\varepsilon\|\operatorname{proj}_{V^\perp}f\|_2$.
Its symmetric distribution has median zero relative
to the slice center. Therefore any reported value
has conditional expected absolute error at least
$\varepsilon\gamma R_{\rm fin}\mathbb E|U_1|$, with
$U$ uniform in the unit ball of the residual dimension
$d_{\rm fin}\le D-1$.
Since $|U_1|\le1$, $\mathbb E|U_1|\ge
\mathbb E U_1^2=1/(d_{\rm fin}+2)\ge1/(D+1)$.
The residual dimension is positive because $k<q$.
As $R_{\rm fin}\le1$, its mean is bounded below by its
mean square. The Bayes risk under this one legitimate
prior is consequently at least
\[
       \frac{\varepsilon\gamma}{D+1}
            (1-1/(D-k+2))^k>0 .
\]
The worst-case expected absolute error is at least
this seed-independent Bayes risk, uniformly over the
entire class of order policies. This proves the theorem,
including the infimum over all such policies, rather
than merely the impossibility of an exactly correct
single policy. The argument with real orders uses
the same measurable ball disintegration and uniform
separating polynomial; the positive domain makes
$x^s$ well defined for every permitted real $s$.
\end{proof}

For the centered Chebyshev law this closes the previous
finite-prefix exception: exact recovery still needs
$\lceil n/2\rceil$ reads even if an algorithm can
pick arbitrarily high orders and privately randomize
its choices. The one-random-read avoidance of complete
saturation is therefore a strictly different guarantee.
The new lower bound can also be applied as a lower
bound under deterministic noise whenever zero noise
is legal. We do not claim it is sharp as a numerical
error level when $k<q$, or uniform in the degree as
it grows; the target-node separation and coefficient
factors can be small. Nor is it a saturation theorem
for deterministic adaptive choices. General
information-based complexity allows classical adaptive
linear observations~\cite{novak}; the key restriction here
is the actual moment-row curve, so arbitrary linear
functionals (such as observing the target itself)
are not additional queries. The geometric sites and
the ball prior directly preserve the probability
constraint rather than replace raw readings by
unrestricted linear information.

\section{Deterministic adaptive saturation avoidance in even degree}
A noiseless exact-answer query budget and the budget for avoiding complete saturation are distinct resources. The preceding nonadaptive result requires \(q=\lceil n/2\rceil\) raw powers to avoid saturation, and the privately randomized result uses one query but guarantees expected rather than deterministic worst-case accuracy. We now give a genuine deterministic adaptive improvement, with a uniform positive accuracy margin in the presence of a sufficiently small bounded error. General recovery on nonsymmetric convex sets can benefit from adaption \cite{novak,knu}; our result uses only raw powers in the same positive measure model, not arbitrary linear information.

Let \(n=2m\), \(m\ge1\), and use
\(T_{2m}(x)=F_m(x^2)\), \(F_m(t)=T_m(2t-1)\).
The pushforward law on \([0,1]\) under \(t=x^2\) can be arbitrary. Every query of \(t^j\) is exactly the original raw power \(x^{2j}\), with identical absolute noise bound \(\sigma\). Use the ordered extremal nodes \(t_i=(1-\cos(i\pi/m))/2\) for \(i=0,\ldots,m\). The two disjoint classes \(S_+\), \(S_-\) of extrema of \(F_m\) have alternating signs and each has at most \(k+1\) elements, where \(k=\lfloor m/2\rfloor\).
Call the optimum deterministic adaptive query count for strict worst-case risk below one at zero noise \(K_{\rm ad}(2m)\); arbitrary positive raw integer orders are available.

\begin{theorem}[A deterministic adaptive saving]\label{th:adaptivehalf}
For all \(m\ge1\),
\[
       K_{\rm ad}(2m)\le\lfloor m/2\rfloor+1 .
\]
The exact count is \(1,2,2,3,3\) at \(m=1,2,3,4,5\), respectively. In particular a deterministic adaptive scheme can asymptotically halve the sufficient count for strict saturation avoidance compared with the exact nonadaptive count \(m\). It does not halve the noiseless exact-identification count, which remains \(m\).
More precisely write \(A_m\) for the sum of absolute nonconstant coefficients of \(F_m\), set
\[
 D_m=\max_{S=S_+,S_-}\sum_{u\in S}\|\ell_{S,u}\|_{\rm coef,1},
 \quad \tau=[16 A_m(D_m+1)]^{-1},\quad
 \epsilon=(\tau/4)^2 ,
\]
where \(\ell_{S,u}\) is the Lagrange cardinal polynomial on \(S\).
For every coordinate error budget \(\sigma\le\tau/2\), a deterministic adaptive scheme using at most \(k+1\) raw queries has worst-case absolute error at most \(1-\epsilon/2\). In addition \(D_m\le2^{m+k}\). The resulting positive noise window and accuracy margin are at least exponentially small in degree, not claimed to attain the full-set saturation radius or a degree-uniform margin.
\end{theorem}
\begin{proof}[Construction and risk]
Every near-extreme law \(\nu\) with \(s\int F_m\,d\nu\ge1-\epsilon\), \(s=\pm1\), admits a probability \(\nu_s\) supported on \(S_s\) whose first \(m\) moments differ from those of \(\nu\) by at most \(2\sqrt\epsilon\), simultaneously. Indeed parameterize \(t=(1+\cos\theta)/2\), \(0\le\theta\le\pi\), and move each point to the nearest extremal angle of sign \(s\). The angular distance \(l\le\pi/m\) obeys \(1-sF_m(t)=1-\cos(ml)\ge 2m^2l^2/\pi^2\). Since \(t\) is \(1/2\)-Lipschitz in angle and \(t^j\) is \(j\)-Lipschitz on \([0,1]\), for \(1\le j\le m\) the change in the moment is bounded by \(\pi\sqrt\epsilon/(2\sqrt2)\le2\sqrt\epsilon\), using Cauchy--Schwarz. Ties can be chosen deterministically. This is a comparison of actual positive probabilities.

Read the \(k\) orders \(1,\ldots,k\) in the \(t\) variable, with the known constant moment one. For each sign form the feasible simplex of probabilities on \(S_s\) whose moments at those orders differ from the reported ones by at most \(\tau\). A near-extreme true law has its projected \(\nu_s\) in that simplex because \(2\sqrt\epsilon+\sigma\le\tau\). If neither simplex is feasible, return zero; if only one is feasible, declare its sign. If both are feasible, choose a deterministic representative \(\widehat\nu_s\) of each (e.g.\ the unique minimizer of squared Euclidean norm of its weights, a measurable choice on the finite closed simplex). Any two members of the same feasible simplex have moment coordinates through \(k\) differing by at most \(2\tau\), with equal mass. Cardinal interpolation (degree \(\le k\)) bounds the \(\ell^1\) difference of their weights by \(2\tau D_m\). Consequently all their moments, of any positive order, differ by at most \(2\tau D_m\).

The two representatives have contrasts exactly \(+1\) and \(-1\); the expansion of \(F_m\) gives at least one order \(1\le j\le m\) such that
\[
 \left|\int t^j\,d\widehat\nu_+-\int t^j\,d\widehat\nu_-\right|
 \ge 2/A_m .
\]
Choose a maximizing order (smallest in case of tie). It cannot lie among the already used \(k\) readings, because their differences are at most \(2\tau<2/A_m\). Read that raw power. If the true law is near sign \(s\), the reported value differs from the representative's predicted moment by at most
\(2\tau D_m+2\sqrt\epsilon+\sigma\le(2D_m+1)\tau\).
The two intervals of these radii are disjoint by the choice of \(\tau\). Declare the sign whose interval contains the reported value, or no sign if neither does. The declaration is correct whenever the true contrast has magnitude at least \(1-\epsilon\), regardless of adaptive bounded errors. Output the declared sign multiplied by \(\epsilon/2\), or zero otherwise. For a near-extreme contrast the absolute error is at most \(1-\epsilon/2\); for any other contrast the same bound follows from the triangle inequality. This yields a strict uniform worst-case improvement, not merely separation of two isolated laws.

For the numerical size of the margin, the leading coefficient of \(F_m\) is \(H=2^{2m-1}\). For either sign \(s\), put \(Q_s(t)=\prod_{u\in S_s}(t-u)\) and \(E_s(t)=\prod_{u\in S_s\cap\{0,1\}}(t-u)\). The zeros at interior extremal sites have multiplicity two and those at endpoints have multiplicity one, hence the polynomial identity
\(F_m(t)-s=H Q_s(t)^2/E_s(t)\) holds after canceling the endpoint factors. At an interior node \(u\in S_s\), the Chebyshev differential equation gives
\(|F_m''(u)|=m^2/[u(1-u)]\). The identity therefore implies
\[
 |Q_s'(u)|^2=\frac{m^2|E_s(u)|}{2H u(1-u)}
          \ge m^2/2^{2m}.
\]
At endpoints, \( |F_m'(u)|=2m^2\) and the other endpoint factor, if present, has absolute value one, giving the same lower bound (indeed a larger one). The numerator of the Lagrange cardinal at \(u\) has coefficient norm \(\prod_{v\in S_s\setminus\{u\}}(1+v)\le2^k\). Thus its coefficient norm is at most \(2^{m+k}/m\), and summing over at most \(k+1\le m\) nodes proves \(D_m\le2^{m+k}\). Also \(A_m=T_m(3)-1\), since all roots of \(F_m\) are positive and its coefficients alternate. This gives the stated exponential rather than superexponential bound on the sufficient noise window and accuracy margin. The actual worst-case optimal adaptive error and optimal saturation threshold are not computed.
\end{proof}

\paragraph{A sharp obstruction to two deterministic queries, including adaptive order choice.}
For \(m\ge4\) take five successive nodes \(t_0<t_1<t_2<t_3<t_4\) of the degree-\(m\) grid. The even-index nodes \(t_0,t_2,t_4\) have one extremal sign and \(t_1,t_3\) the other. We use original measures symmetric under \(x\mapsto-x\) to make every odd raw moment zero; every even one is a positive power of \(t\). If the first query is odd, give zero; the remaining single fixed query admits an extreme alias by the earlier nonadaptive lower bound, which can be made symmetric. If the first query is \(x^{2s}\), \(s\ge1\), give the exact value \(w=t_2^s\). Whatever the deterministic policy chooses next, the opposite-sign probability supported on \(t_1,t_3\) can match that first moment by a unique convex mixture. For an odd second query both signs can have symmetric laws with zero output. For an even second query \(x^{2r}\), set \(z=t^s\); the function \(z\mapsto z^{r/s}\) is convex or concave (or linear). The expectation of this function for the chosen \(t_1,t_3\) mixture lies between its value at \(w\) and its chord between \(t_0^s,t_4^s\) at \(w\), because these endpoints enclose both mixture sites. Both extremes in this interval are realized by the first-sign laws: the atom at \(t_2\) and the mixture at \(t_0,t_4\) with the same first reading. Mixing those two laws gives identical readings of both powers while remaining supported at the first-sign extrema. Lift both laws symmetrically to the physical \(x\) interval. This is a common actual transcript, with opposite contrast \(+1,-1\); both must incur worst-case risk at least one. The adversary response to the first reading is independent of the second choice, so the argument handles arbitrarily large or repeated orders and early stopping after one query. Positive noise permits these noiseless transcripts as well.

For \(m=1\) zero queries saturate and one suffices. For \(m=2,3\) the earlier fixed single-query lower bound and the construction prove count two. For \(m=4,5\) the above lower and the construction prove count three. This proves the asserted small-degree exact counts. For \(m\ge6\) this argument gives only a lower bound of three; no matching generalized adaptive lower is claimed. The earlier exact noiseless reconstruction lower for arbitrary adaptive randomized queries remains \(m\), because the present classification of near-extreme laws does not determine intermediate contrast values. This distinction between avoiding a saturated risk, a useful fixed accuracy margin, and exact reconstruction is essential.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\section*{Data and code availability}
The results are analytic. The accompanying source and finite diagnostic scripts are provided for reproducibility; no external experimental dataset is used. The finite diagnostics do not certify the asymptotic results or the open optimal adaptive counts.

\end{document}